\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Lin Tao},pdftitle={Stable curvature recovery from dipole transmission probabilities}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb{R}}

\newcommand{\HH}{\mathbb{C}_{+}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Sec}{\mathcal{S}}
\newcommand{\supp}{\operatorname{supp}}

\allowdisplaybreaks[1]

\title{Stable curvature recovery from dipole\\ transmission probabilities in a clamped shell model}
\author{Lin Tao\\
  {\small Independent Researcher, Shanghai, China}\\[-1pt]
  {\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}
  \quad ORCID \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider a static spherical metric that agrees with Schwarzschild near the
horizon and near infinity, with a fixed tortoise coordinate and a signed
effective source whose mass profile is built from at most four overlapping,
fixed-shape shells.
The scalar monopole scattering is unchanged across this family. For the
dipole, transmission probabilities on any fixed positive-frequency interval
instead determine the shell profile with a uniform Lipschitz estimate.
Almost every choice of seventeen frequencies in the interval gives the same
type of estimate. Consequently, with deterministic absolute probability
errors bounded by \(\eta\), the minimax error of the angular sectional
curvature at areal radius \(4M\) has order \(\eta/M^2\) at known mass \(M\).
The proof uses the sharp Schwarzschild dipole tail to separate the two
left Cauchy data, and confluent divided differences to control secants through
shell collisions. No energy condition on an ordinary matter model is assumed.
\end{abstract}

\section{Model and main result}\label{sec:model}
Work in units \(G=c=1\). Let \(M>0\) be known, let \(z=r/M>2\) for areal
radius \(r\), and set
\begin{equation}\label{eq:metric}
 f(z)=1-\frac2z,\qquad F_u(z)=f(z)-\frac{2u(z)}{z},\qquad
 ds_u^2=-\frac{f(z)^2}{F_u(z)}\,dt^2+\frac{dr^2}{F_u(z)}
          +r^2d\Omega^2.
\end{equation}
The normalization of \(t\) at infinity, the horizon neighborhood,
and the mass at both ends are fixed. Define the fixed shape and the
admissible profiles by
\begin{equation}\label{eq:profiles}
 \begin{gathered}
 b(s)=
 \begin{cases}
 \exp\!\big(1-(1-s^2)^{-1}\big),& |s|<1,\\
 0,& |s|\ge1 ,
 \end{cases}
 \qquad B_c(z)=b\big(2(z-c)\big),\\
 \U=\left\{\sum_{j=1}^{n}a_j B_{c_j}:
 0\le n\le4,\ a_j\in\R,\ \frac{15}{4}\le c_j\le\frac{17}{4},
 \ \left\|\sum_{j=1}^{n}a_jB_{c_j}\right\|_\infty<\frac12
 \right\}.
 \end{gathered}
\end{equation}
The norm here is the supremum in \(z\), or equivalently in the tortoise
coordinate below. The fixed shell half-width is \(M/2\) in areal radius.
The bound is on the combined profile, not on the individual signed
amplitudes. The support is contained in \([13/4,19/4]\) in \(z\);
there \(F_u\ge (z-3)/z\ge 1/13\) even on the sup-norm closure
\(K=\overline{\U}\). Elsewhere the metric is exactly Schwarzschild. In
particular, no extra horizon is inserted.

The radial null tortoise coordinate \(r_*\) satisfies \(dr_*/dr=1/f\).
Fix its additive constant by
\[
 x=\frac{r_*}{M}=z+2\log(z/2-1),
 \qquad k=M\omega .
\]
To see the scalar wave reduction, put \(A_u=f^2/F_u\).
The two-dimensional radial part of the metric in \((t,r_*)\) is
\(A_u(-dt^2+dr_*^2)\). For a massless minimally coupled scalar mode
\(e^{-i\omega t}Y_{\ell m}y/r\), the radial equation has potential
\(r^{-1}\partial_{r_*}^2r+A_u\ell(\ell+1)/r^2\) in the physical coordinate.
Since \(\partial_{r_*}r=f\), the dimensionless equation is
\begin{equation}\label{eq:potential}
 -y''+Q_{u,\ell}y=k^2y,\qquad
 Q_{u,\ell}=\frac{2f}{z^3}+\frac{f^2}{z^2 F_u}\,\ell(\ell+1),
\end{equation}
where primes on radial wave functions denote \(x\)-derivatives.
The \(\ell=0\) equation is independent of \(u\); all its scattering data
are identical in the fixed coordinate. From now on \(Q_u=Q_{u,1}\).
For incidence from infinity, let \(T_u(k)\) be the transmission
coefficient for the whole-line equation \eqref{eq:potential} with unit
incident flux, and let \(P_u(k)=|T_u(k)|^2\).
The angular \emph{ambient} sectional curvature (unit spheres have positive
curvature by convention) is \((1-|\nabla r|^2)/r^2=(1-F_u)/r^2\). At \(4M\)
it is
\begin{equation}\label{eq:target}
 L_M(u)=\frac{1+u(4)}{32M^2}.
\end{equation}

The metric defines an effective stress tensor through Einstein's equation,
rather than through a prescribed matter model. In particular the
stationary-frame energy density is \(m_u'(r)/(4\pi r^2)\), with mass
function \(m_u(r)=r(1-F_u)/2=M(1+u(r/M))\) and derivative with respect to
\(r\). For a nonzero compactly supported \(u\), that derivative changes
sign. Thus the nontrivial profiles are excluded if one imposes the weak
energy condition in this exact two-end clamping.

Let \(I\Subset(0,\infty)\) be any compact interval of positive length in
the scaled frequency \(k\). A data set \(S\) is either \(I\) or an ordered
tuple of probes in \(I\), and \(\|\cdot\|_{\infty,S}\) is the corresponding
supremum or maximum. Define
\[
 {\cal R}_{M,S}(\eta)=
 \inf_{\widehat L}\ 
 \sup_{\substack{u\in\U\\ \|e\|_{\infty,S}\le\eta}}
 \left|\widehat L(P_u|_S+e)-L_M(u)\right|,
\]
where \(e\) is deterministic and may vary arbitrarily across the measured
frequencies.

\begin{theorem}\label{thm:main}
For \(S=I\), and for every \(S\) in a relatively open, full-measure
subset of \(I^{17}\), there is a constant \(\gamma_S>0\) such that
\begin{equation}\label{eq:lipschitz}
 \|P_u-P_v\|_{\infty,S}\ge \gamma_S\|u-v\|_\infty
 \qquad (u,v\in K).
\end{equation}
In both cases,
\begin{equation}\label{eq:minimax}
 {\cal R}_{M,S}(\eta)=\Theta_S(\eta/M^2)\qquad(\eta\downarrow0).
\end{equation}
The constants are independent of \(M\) when the scaled frequencies are
fixed. The statement does not give conditioning uniformly over moving
windows or over the set of good tuples.
\end{theorem}

For a fixed physical frequency window at a given known \(M\), apply the
theorem to its image under \(\omega\mapsto M\omega\). Seventeen is a
sufficient count, not a lower bound. All estimates concern the exact
nonlinear scattering map. Analytic continuation is used to prove exact
separation; the estimator itself only compares predicted data at
measured frequencies.

The analytic input is Hintz's sharp dipole Price law \cite{Hintz}, applied
only to the unperturbed Schwarzschild exterior. Inverse-black-hole
results such as \cite{DaudeNicoleau} use a different data type: complex
coefficients across angular momenta at fixed energy for a Dirac problem.
Here the input is a probability at one fixed angular momentum across
frequencies. The compact-model stability strategy is related to
\cite[Theorems 2.2, 2.5--2.6]{AlbertiArroyoSantacesaria}.
Rather than assume a smooth manifold or disjoint compact strata, we
control the limiting secants where signed shells collide and directly
count generic point evaluations.

The count $17=2\cdot 8+1$ follows the generic experiment principle of
Sontag \cite{Sontag}. Here the bump is flat at its support boundary,
so we do not assume joint analyticity in the centers and frequency.
Moreover, separating pairs alone would leave open whether the inverse
is Lipschitz. We must also separate all limits of normalized differences.

Fixing $z(x)$ is essential to the inference from potential to geometry.
In a general metric $A(x)(-dt^2+dr_*^2)+r^2d\Omega^2$, the dipole
potential $z''/z+2A/z^2$ permits a change of $z(x)$ compensated by
a change of $A$. Our constraint removes this freedom. The same scalar
reduction underlies the author's companion study of isoscattering
exteriors with dominant-energy shells. That construction allows $z(x)$
to vary and is not used here.

\section{Two analytic properties of the dipole equation}\label{sec:analytic}

Choose \(A<B\) in \(x\) strictly enclosing the common support of the
profiles. For real profiles with \(F_u>0\), \(Q_u>0\) and has fixed
integrable tails, exponential on the left and \(O(x^{-2})\) on the right.
The left and right Jost solutions \(l_u(x,k)\) and \(r_+(x,k)\) are
normalized by \(e^{-ikx}\) as \(x\to-\infty\) and \(e^{ikx}\) as
\(x\to+\infty\), respectively. We use \(r_+\) only on \(x\ge B\), where
it is common to the entire family. Write \(\HH=\{k:\Im k>0\}\) and
\[
 m(k)=\frac{r_+'(B,k)}{r_+(B,k)}.
\]
These solutions are holomorphic on \(\HH\) and continuous up to the
nonzero real axis, by the Volterra equations with their plane-wave
factors removed. If \(r_+(B,k)=0\) in \(\HH\), it would give a Dirichlet
eigenvalue \(k^2\) of the nonnegative half-line operator. In \(\HH\)
either \(k^2\) is nonreal or \(k\) is purely imaginary and \(k^2<0\).
For real nonzero \(k\) the outgoing conserved current rules out
\(r_+(B,k)=0\) as well. At the left end, exponential decay gives
holomorphic \(l_u(B,k)\) and \(l_u'(B,k)\) in a complex neighborhood
of \(k=0\). Indeed the divided Volterra kernel at distance \(s\) is
bounded by \(s\exp(2|\Im k|s)\), which is integrable against the
left tail for sufficiently small \(|\Im k|\). One can construct the
solution first on \(x\le A\), where it is independent of \(u\), and
then use the analytic initial-value equation on \([A,B]\).

\begin{lemma}\label{lem:weyl}
The common exterior slope \(m\) extends continuously to zero from the
closed upper half-plane and has \(m(0)<0\). It has no meromorphic germ at
zero agreeing with it on the upper side.
\end{lemma}

\begin{proof}
Use Schwarzschild with \(M=1\), so \(Q_0=Q_{0,1}\), and put
\(H_0=-\partial_x^2+Q_0\). The zero-energy solutions
\[
 p(x)=z(z-1),\qquad
 d(x)=p(x)\int_x^\infty p(s)^{-2}\,ds
\]
satisfy \(W(p,d)=-1\), with \(W(a,b)=ab'-a'b\).
The equation for \(p\) follows by direct substitution using
\(\partial_x=f\partial_z\), and \(d\) follows by reduction of order.
Here \(p\) is horizon regular and strictly positive, and
\(d\sim(3z)^{-1}\) at infinity. Also \(d>0\) and \(d'<0\), since
\(d''=Q_0d>0\) and \(d\) decays.

Choose a smooth cutoff \(\chi(x)\) that rises from zero to one across a
compact interval strictly left of \(B\), and a smooth compactly supported
time function \(g\) with \(\int g(t)\,dt=1\). Let \(Y(t,x)\) be the retarded
solution of
\[
 (\partial_t^2+H_0)Y(t,x)=g(t)q(x),
 \qquad q=H_0(\chi d).
\]
The source \(q\) is compactly supported entirely left of \(B\). The
regular, decaying static response to \(q\) is \(\chi d\); uniqueness
follows from the nonzero Wronskian of \(p\) and \(d\).
For the scalar wave, the field \(z^{-1}Y(t,x)Y_{1m}(\Omega)\) (take a real
dipole harmonic) has compact forcing after multiplying the source by
the smooth coefficient \(-1/(zf)\) on its support. The decaying static
scalar response is \(\chi d\,Y_{1m}/z\), hence its \(z^{-2}\) coefficient
is exactly \(Y_{1m}/3\). Indeed, the projection onto the regular reduced solution
is $\int p q\,dx=-[W(p,\chi d)]_{-\infty}^{+\infty}=1$.
The switch between the time used in the
Schwarzschild tail theorem and static time is a spatial shift on every
compact annulus. It changes neither the time-integrated forcing nor
the leading local large-time coefficient.

In the notation of \cite[Section 5, (5.5), (5.7)--(5.8)]{Hintz}, the nonzero
static coefficient is \(Y^{(0)}\). Theorem 5.1, Remark 5.2 and the
sharpness calculation after (5.8) then give a nonzero dipole tail
with a power-improved remainder on compact annuli. The leading spatial
factor is the horizon-regular homogeneous dipole \(p/z=z-1\) in
scalar variables. In reduced variables, for some \(C_B\ne0\) and
\(\epsilon>0\),
\begin{equation}\label{eq:tail}
 Y(t,B)=C_Bt^{-5}+O(t^{-5-\epsilon}),\qquad
 \partial_xY(t,x)=O(t^{-5})\ \text{locally near }B .
\end{equation}
In particular this is a source that excites the leading tail, not just
one to which an upper decay bound applies.

Let \(V(k,x)=\int e^{ikt}Y(t,x)\,dt\) for \(k\in\HH\).
The retarded Duhamel formula gives
\(V(k,\cdot)=\widehat g(k)(H_0-k^2)^{-1}q\). This identity follows from
the spectral theorem since \(H_0\ge0\) and the sine propagator
divided by \(\sqrt{H_0}\) has norm at most its elapsed time. At \(k=0\),
the identification with the static inverse follows from the constant
term of the local resolvent expansion in \cite[Section 5, (5.1) and (5.7)]{Hintz}.
In particular
\(V(0,B)=d(B)>0\) and \(V_x(0,B)=d'(B)\). Retarded support in time and
the integrable local bounds \eqref{eq:tail} give continuity of both
traces from the entire closed upper half-plane. On the right,
\(V(k,\cdot)\) is a multiple of \(r_+(k,\cdot)\) by the decaying
boundary condition, so near zero
\(m(k)=V_x(k,B)/V(k,B)\). This has limit \(d'(B)/d(B)<0\).

Now suppose that \(m\) had a meromorphic germ there. Its finite limit
would remove any pole. Write the Green function for points to the left
of \(B\) by propagating the right solution with Cauchy data \((1,m(k))\)
at \(B\) and pairing it with \(l_0\) on the left. The denominator
\(l_0(B,k)m(k)-l_0'(B,k)\) is nonzero at zero: \(l_0(\cdot,0)\)
is proportional to \(p\) and \(W(p,d)=-1\).
Thus the resolvent kernel with an observation at \(B\) and source in
\(\supp q\) would be analytic at zero, and so would \(V(k,B)\).
But \eqref{eq:tail} gives, by differentiating along \(k=i\tau\),
\[
 \frac{d^4}{d\tau^4}V(i\tau,B)
   = C_B\log(1/\tau)+O(1)\qquad(\tau\downarrow0).
\]
Indeed the leading integral is \(C_B\int_1^\infty e^{-\tau t}\,dt/t\)
and the remainder has a finite fourth time moment. This contradicts
analyticity and proves the assertion about the slope itself.
\end{proof}

\begin{lemma}\label{lem:positive}
The measurement \(P_u(k)\) and its source derivatives are real
analytic in real \(k>0\). On any \(I\) as in Theorem~\ref{thm:main}, the
map \(u\mapsto P_u|_I\) is continuously differentiable in the sup norm
on the open admissibility domain of supported continuous profiles.
\end{lemma}

\begin{proof}
The left Cauchy data at \(B\) continue across each positive \(k\) by the
exponential left tail and finite-interval propagation. For the right
end, the equation \(z=x-2\log(z/2-1)\) can be solved holomorphically
for all sufficiently large \(x\) in a fixed sector about the positive
axis: on disks \(|z-x|\le C\log |x|\), the map on the right sends the
disk into itself for sufficiently large \(C,|x|\) and its derivative
in \(z\) has modulus \(O(|x|^{-1})\). Use the branch real for large
real \(z\). The resulting \(Q_0(x)\) is holomorphic and \(O(|x|^{-2})\)
in a smaller sector.

For \(k\) near \(k_0>0\), start at large real \(R\) and construct
\(e^{-ikx}r_+(x,k)\) on \(R+e^{i\theta}[0,\infty)\), with small
\(\theta>0\) and \(\Im(ke^{i\theta})>0\). The Volterra kernel for
increments \(s\) along this ray is
\((e^{2iks}-1)/(2ik)\). It is bounded locally in \(k\), so the ordered
iterations converge normally by the exponential series in the ray
integral of \(|Q_0|\). These iterations and their first \(x\)-derivative
at \(R\) agree with the real-ray ones where \(\Im k>0\). To check this,
write each ordered integral in successive increments and rotate one
increment at a time. The exponentials stay bounded throughout the
intervening wedge when \(\Im k>0\) near \(k_0\). Potential factors at
partial sums are bounded by constants times
\((R+\sum |s_j|)^{-2}\), with the sum taken over the corresponding
initial segment of increments. The product is integrable by the
ordered-integral bound. On the closing arc for one increment with
the others fixed, at least the factor at that increment's endpoint
is \(O(|s|^{-2})\). Replacing the first kernel by its derivative
preserves boundedness and the same argument. Thus the data at \(R\),
and by propagation those at \(B\), are holomorphic near \(k_0\).

The determinant \(D_u=W(l_u,r_+)(B,k)\) gives the usual flux identity
\begin{equation}\label{eq:flux}
 P_u(k)=\frac{4k^2}{|D_u(k)|^2}\qquad(k>0).
\end{equation}
For example, expanding \(l_u\) in the two plane waves on the right,
its coefficient of the incident wave is \(D_u/(2ik)\).
\(D_u\) does not vanish on the nonzero real axis because the two pure
outgoing currents have opposite signs. Holomorphy of the Cauchy data
gives the real analyticity of \eqref{eq:flux}. On \([A,B]\), dependence
on \(u\) is through the smooth sup-norm map \(u\mapsto Q_u\) on \(F_u>0\).
The linear initial-value integral equation on this interval is smooth
in the potential and holomorphic in \(k\), as seen by its convergent
Picard series and differentiated series. These facts also give the
asserted sup-norm differentiability and real analyticity of the
directional derivatives. For smooth finite-dimensional parameter
families of profiles the frequency derivatives of all orders are
smooth in those parameters.
\end{proof}

\section{What exact probability data determine}\label{sec:phase}
The matched Cauchy data at \(B\) will be used both for finite
differences and for directional derivatives. Throughout, all
perturbation directions are real and supported strictly in \((A,B)\).

\begin{lemma}\label{lem:cauchy}
If \(P_u=P_v\) on \(I\), the left Cauchy data of \(u,v\) at \(B\) agree
for all \(k\in\HH\). If \(DP_u[h]=0\) on \(I\), the directional
derivatives of the left Cauchy data at \(B\) both vanish for all
\(k\in\HH\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:positive}, the identity in either case extends to
all \(k>0\); conjugation extends the corresponding identity to the
negative real axis. Consider the holomorphic functions
\[
 R(k)=D_u(k)/D_v(k),\qquad H(k)=\dot D_u[h](k)/D_u(k),
\]
respectively. A zero of any \(D_u\) in \(\HH\) would give a whole-line
\(L^2\) solution of a nonnegative self-adjoint operator at \(k^2\), which
is either nonreal or negative. Thus \(R,1/R,H\) are holomorphic there.
Here and below the dot denotes variation in the real direction \(h\).

At zero, cancel the common \(r_+(B,k)\) from the determinants and replace
\(D_u\) by
\[
 J_u=l_u(B,k)m(k)-l_u'(B,k).
\]
The left zero-energy solution starts at one with derivative tending to zero
at the horizon.
Its integral equation at zero has nonnegative kernel and positive
potential, hence \(l_u(B,0)>0\) and \(l_u'(B,0)>0\). By
Lemma~\ref{lem:weyl}, \(J_u(0)<0\). Hence \(R,1/R,H\) are continuous on the
whole real boundary, including at zero. At large \(|k|\) in the closed
upper half-plane, the kernels for the stripped plane waves have bound
\(1/|k|\). Their factors at \(B\) are \(1+O(|k|^{-1})\) with
spatial derivatives \(O(1)\). The variation of the left factor has
bounds \(O(|k|^{-1})\) and \(O(1)\), respectively, by inserting one
integrable potential variation in the differentiated series. It
follows that \(D_u/(2ik)=1+O(|k|^{-1})\) and
\(\dot D_u[h]/(2ik)=O(|k|^{-1})\), uniformly on that half-plane.

Equal probabilities give \(|R|=1\) on the real boundary. The maximum
modulus principle on expanding half-disks, applied to \(R\) and \(1/R\)
using their limit one, gives \(R\equiv1\).
Similarly, \(DP_u[h]=-2P_u\Re H\) on the real axis away from zero, so
\(\Re H=0\) on the boundary. The harmonic maximum principle on the
same half-disks and the limit \(H\to0\) give \(H\equiv0\).
In particular, infinitesimal phase is controlled directly, not
inferred from global injectivity alone.

After the cancellation, either identity gives \(a(k)m(k)=a_1(k)\),
where \(a,a_1\) are the respective differences or directional
derivatives of \(l_u(B,k)\) and \(l_u'(B,k)\). They are analytic through
zero. A nonzero germ of \(a\) would make \(m\) meromorphic by division,
contrary to Lemma~\ref{lem:weyl}. Thus both germs vanish, and analytic
continuation gives the two claims in \(\HH\).
\end{proof}

\section{Collision limits and exact separation}\label{sec:collision}
For \(n\) sorted centers \(c_1,\ldots,c_n\) in
\([15/4,17/4]\), use the Newton columns
\[
 N_j(z)=[c_1,\ldots,c_j] B_{\bullet}(z),\qquad 1\le j\le n,
\]
the divided differences in the center variable.
They depend smoothly on the nodes through all collisions, in every
fixed \(C^q\) norm. For completeness the confluent extension is the
integral of the \((j-1)\)-st center derivative over
\(\{s_i\ge0:\sum_{i=1}^{j-1}s_i\le1\}\), evaluated at
\(c_1(1-\sum s_i)+\sum_{i=1}^{j-1}s_i c_{i+1}\). This formula follows by
iterated integration of the fundamental theorem of calculus and has
simplex volume \(1/(j-1)!\). At distinct nodes the columns are the
usual triangular Newton basis for the span of the translates.
With multiplicities \(m_c\) at the distinct centers \(c\), they span
the jets \(\partial_c^s B_c\), \(0\le s<m_c\). Indeed adding a node at
\(c\) that already has \(s\) occurrences adds its order-\(s\) derivative
with coefficient
\[
 \left(s!\prod_{\substack{i<j\\c_i\ne c}}(c-c_i)\right)^{-1},
\]
as seen by coalescing distinct nodes in
\(\sum_i B_{c_i}/\prod_{l\ne i}(c_i-c_l)\).
This gives a triangular change of basis also in the confluent case.

The jets are linearly independent, and every nontrivial finite jet
combination has a strict fixed sign immediately to the left of its
rightmost support endpoint. To see this, take its largest active
center \(c\) and look to the left of \(z=c+1/2\) so close that all
lower centers have vanished. For \(\delta=c+1/2-z\downarrow0\),
\[
 \log B_c=1-\frac{1}{4\delta(1-\delta)},\qquad
 \frac{\partial_c^s B_c}{B_c}\sim 4^{-s}\delta^{-2s}.
\]
The term obtained by multiplying \(s\) first derivatives of
\(\log B_c\) has pole order \(2s\); each other term has smaller pole
order. Hence the highest nonzero jet at \(c\) determines the sign.
The exponential flatness of the shape at the endpoint causes no
cancellation of this sign conclusion.

The continuous function
\(\|\sum_{j=1}^n d_j N_j\|_\infty\) therefore has a positive minimum
over sorted node lists and Euclidean unit coefficient vectors,
for each \(1\le n\le8\). Consequently, bounded profiles have
uniformly bounded Newton coefficients, even when their original
amplitudes diverge. Pad a list to four nodes, allowing repeats and
zero coefficients. Subsequences of node lists and Newton
coefficients show that \(K\) is compact in the sup norm, that each of
its elements has a four-node jet representation, and that any
sequence of normalized secants of \(K\) has a subsequence converging
in the sup norm to a norm-one jet combination on an eight-node
list. For the last claim take the sorted union of the endpoint
lists, with multiplicity; their two jet spans each embed in its
span. The coefficient bound applies to their normalized
difference. Convergence along the chosen subsequences holds also
in every fixed \(C^q\) norm. No equality between all four-node jet
combinations and \(K\) is required.

\begin{lemma}\label{lem:separation}
The map \(P|_I\) is injective on \(K\). At every \(u\in K\),
\(DP_u[h]|_I\ne0\) for every nonzero finite jet direction \(h\) on
the permitted center range.
\end{lemma}

\begin{proof}
The left data at \(A\) already agree for any two backgrounds, and
their derivatives in \(h\) vanish at \(A\), since the left tail is
fixed. Applying Lemma~\ref{lem:cauchy} at \(B\) and integrating the
Lagrange identity yields, in the finite and infinitesimal comparisons
respectively,
\begin{equation}\label{eq:identities}
 \begin{split}
 0&=\int_A^B (Q_u-Q_v)l_v(x,k)l_u(x,k)\,dx,\\
 0&=\int_A^B DQ_u[h]\,l_u(x,k)^2\,dx.
 \end{split}
\end{equation}
For example, the derivative of \(W(l_v,l_u)\) is the first
integrand, and the differentiated equation for \(\dot l_u\) gives
the second. On their support the potential factors are
\begin{equation}\label{eq:polfactor}
 Q_u-Q_v=\frac{4f^2(u-v)}{z^3F_uF_v},\qquad
 DQ_u[h]=\frac{4f^2h}{z^3F_u^2}.
\end{equation}
Thus if \(u-v\) or \(h\) is nonzero, the corresponding factor is
strictly one sign on some \((a,b_*)\) at its rightmost endpoint and
vanishes on \((b_*,B]\). Choose a closed nondegenerate interval
\([c,d]\subset(a,b_*)\) with a strictly positive lower bound for its
absolute value.

Evaluate \eqref{eq:identities} at \(k=i\kappa\), \(\kappa>0\).
The left Jost solution is real there and
\(l_u(x,i\kappa)=e^{\kappa x}(1+O(\kappa^{-1}))\) uniformly on
\([A,B]\), by the Volterra bound used above. For large \(\kappa\)
the product in either integral therefore lies between positive
constant multiples of \(e^{2\kappa x}\). The fixed-sign part
over \((a,b_*)\) has magnitude at least a constant times
\(e^{2\kappa c}\) by the subinterval \([c,d]\), whereas the contribution
from \([A,a]\) is \(O(e^{2\kappa a})\). This contradicts the vanishing
integral since \(c>a\).
\end{proof}

\section{From the window to seventeen generic probes}\label{sec:sampling}
Take the compact closure \(\Sec\) of all triples
\[
  (u,v,h),\qquad u,v\in K,\quad u\ne v,\qquad
  h=(u-v)/\|u-v\|_\infty .
\]
Compactness follows from the divided-difference bounds just proved.
On \(\Sec\) use the continuous map to \(C(I)\),
\begin{equation}\label{eq:G}
 G(u,v,h;k)=\int_0^1 DP_{v+t(u-v)}[h](k)\,dt .
\end{equation}
The segment keeps the positive denominator margin, even if it leaves
\(K\). Off the diagonal this is the normalized data difference.
On the diagonal it is \(DP_u[h]\) with \(\|h\|_\infty=1\). By
Lemma~\ref{lem:separation}, no member of this compact family
vanishes identically on \(I\). The minimum of its \(C(I)\) norm is
therefore positive, proving \eqref{eq:lipschitz} for \(S=I\).

For the sampling assertion, it is important to parameterize the
possible common base points of diagonal limits along with their
limiting directions. We use two covers for zero tests:
\begin{itemize}
\item For off-diagonal triples, two four-node lists and their four
Newton coefficients per endpoint give at most sixteen parameters.
Use \(g(\lambda,k)=P_u(k)-P_v(k)\) to test zeros, without differentiating
the sup norm.
\item For a diagonal triple, pass to convergent four-node lists on
both sides along an approximating sequence. At distinct limiting
centers \(c_j\), let the counts be \(p_j,q_j\) with
\(\sum_j p_j=\sum_j q_j=4\). The diagonal base \(w\) belongs to
both limiting endpoint spans by the separate coefficient bounds;
independence of the union jets forces \(w\) to have orders below
\(\min(p_j,q_j)\) at \(c_j\). The direction \(h\) has orders below
\(p_j+q_j\) there. For \(r\) distinct locations and
\(s=\sum_j \min(p_j,q_j)\), this gives \(r+s\) parameters for the
joint locations and base coefficients, and eight for the direction
coefficients. Since each cluster has \(\max(p_j,q_j)\ge1\),
\[
 r+s\le\sum_j\big(\max(p_j,q_j)+\min(p_j,q_j)\big)=8.
\]
Divide all direction coefficients by a chosen nonzero one, making it
one and preserving the zero test \(g(\lambda,k)=DP_w[h](k)\).
This leaves at most fifteen parameters. Both coinciding centers
and vanishing amplitudes are included.
\end{itemize}
All zero tests have smooth local extensions in their parameters by
the simplex formula or jet formula, allowing slightly extended
center ranges within the fixed \((A,B)\) and using the positive
denominator margin. The nonvanishing assertion is needed only at
actual triples. There are finitely many multiplicity and normalization
patterns and the relevant parameter spaces admit countable local
covers.

Fix one such cover with \(d\le16\) parameters. Because each zero test
at a relevant parameter is not identically zero and is real analytic
in \(k\), each root has finite order. Stratify the incidence set
\[
  g(\lambda,k_1)=\cdots=g(\lambda,k_{17})=0
\]
by the vector of exact root orders \(m_i\ge1\). At a point in any such
stratum the equations
\[
  \partial_k^{\,m_i-1}g(\lambda,k_i)=0,\qquad 1\le i\le17 ,
\]
have a diagonal frequency Jacobian with nonzero diagonal
\(\partial_k^{\,m_i}g(\lambda,k_i)\). The implicit function theorem puts
the stratum locally in a smooth graph over the parameters. This claim
does not assert that roots of other orders near this point are in the
same graph. By second countability there are countably many local
patches per stratum, and each frequency projection, being contained
in the image of a locally Lipschitz map from a \(d\)-dimensional
domain, has seventeen-dimensional measure zero. The order vectors
are countable. Thus, outside one null set, no element of the compact
family \eqref{eq:G} vanishes on all seventeen frequencies.

For every such tuple \(S\), the minimum of \(\|G\|_{\infty,S}\)
over \(\Sec\) is strictly positive by compactness. Moreover the minimum
is continuous as a function of \(S\) on \(I^{17}\), by uniform
continuity of \(G\) on the product of compact sets. Its strict
positivity set is relatively open and has full measure. We may also
exclude repeated frequencies without affecting either property.
This proves \eqref{eq:lipschitz} on that set, with
\(\gamma_S=\min_{\Sec}\|G\|_{\infty,S}\).

\section{Minimax bound and scope}\label{sec:minimax}
For a datum \(y=P_u|_S+e\), choose any minimum-discrepancy fit
\(\widehat u\in K\) in the norm \(\|\cdot\|_{\infty,S}\). This minimizer
exists by compactness, even if \(e\) is discontinuous. The predicted
data of \(u,\widehat u\) differ by at most \(2\eta\). Combining
\eqref{eq:target} and \eqref{eq:lipschitz} gives
\[
 {\cal R}_{M,S}(\eta)\le \frac{\eta}{16\gamma_S M^2}.
\]
For the lower bound set
\(C_I=1+\sup_{0\le s\le1/4}\|DP_{sB_4}[B_4]\|_{\infty,I}<\infty\).
Take \(u=0\) and \(v=tB_4\), with \(t=2\eta/C_I\le1/4\) for small
\(\eta\). Their data differ by at most \(2\eta\) on the whole
window, hence their data midpoint can arise from either with errors
at most \(\eta\). Since \(B_4(4)=1\), every estimator has worst error
at least half their target separation:
\[
 {\cal R}_{M,S}(\eta)\ge\frac{t}{64M^2}
   =\frac{\eta}{32C_I M^2}.
\]
This lower bound holds also after restriction to any probes in the window.
Together the bounds prove \eqref{eq:minimax}.

Neither bound requires observing scattering phases, continuing noisy
data outside the window, or approximating the nonlinear forward map by
its Born derivative. The result is restricted to the known mass and
the exact two-end-clamped, fixed-shape, signed effective-source model
\eqref{eq:metric}--\eqref{eq:profiles}. The finite count is not an
optimal-design result: it gives neither a lower bound on necessary
probes nor a certified numerical noise gain. In particular it says
nothing about coalescing probes, arbitrary shrinking shells,
general regularity-bounded profiles, uncoupled metric coefficients,
or physical matter satisfying an energy condition.

\section*{Declarations}
\noindent\textbf{Funding.} None. \quad
\textbf{Conflicts of interest.} None.

\noindent\textbf{Data availability.} All arguments are in the article.
No datasets were used. Supplementary Python code checks algebra and collision counts.

\noindent\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work. OpenAI Codex also prepared the supplementary verification code. The author is responsible for the manuscript.

\end{document}